\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=239mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\title[Primitive sums and fourth-full progressions]{Primitive sums and arithmetic progressions\\ of integers fourth-full away from two and three}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.primitive-sums-fourth-full-progressions}{alphaXiv preprint}, 15 December 2026}
\hypersetup{pdftitle={Primitive sums and arithmetic progressions of integers fourth-full away from two and three},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, I}}
\begin{document}
\begin{abstract}
Assume a spectral height comparison and local estimates from OpenAI's
proposed proof of Beal's conjecture. A primitive positive sum $a+b=c$
in which $abc$ is fourth-full outside two and three then reduces to
$1+1=2$, $1+2=3$, $1+3=4$ or $1+8=9$, up to order.
At multiplicity nineteen we replace the finite searches by a short
proof under the same height hypothesis. Primitive progressions of
$k$-full positive integers have length at most two for $k\ge4$,
and this bound is attained. We give explicit height bounds in terms
of the primes of low multiplicity and apply them to products with
few distinct factors. Under rational $abc$ we remove Sikora's
quadratic spread restriction for factors at least three. We give a sharp
radical estimate when the least factor is two. For elliptic curves over $\mathbb Q$ with full
rational two-torsion, the eighth-full denominator condition outside
two and three selects precisely four $j$-invariants.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, I}{Primitive sums and fourth-full progressions}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
In a three-term arithmetic progression the middle term enters the
relation with coefficient two. This small coefficient changes the
question about prime multiplicities. Dividing out a common factor can
remove a power of two, and doubling a term can create a single factor
of two. We therefore start with a sum in which the primes two and
three are unrestricted, and recover the progression only at the end.

For a rational prime $p$, let $v_p$ be the valuation with $v_p(p)=1$. A positive integer $x$ is \emph{$k$-full outside $S$}, for a set $S$ of primes, if $v_p(x)=0$ or $v_p(x)\ge k$ whenever $p\notin S$. We allow $x=1$, and omit the qualification when $S=\varnothing$. Write $S_0=\{2,3\}$. A progression $u,u+d,\ldots,u+(\ell-1)d$ is primitive if $u,d$ are positive and $\gcd(u,d)=1$. Let $A_S(k)$ be the supremum of the lengths of primitive progressions of $k$-full numbers outside $S$, and $A_S^\infty(k)$ the corresponding supremum for lengths attained infinitely often. As usual, $A(k)$ and $A^\infty(k)$ refer to $S=\varnothing$.

Erd\H{o}s~\cite{erdos} asked how long such progressions can be when every prime divisor has high multiplicity. Bajpai, Bennett and Chan~\cite[Theorem~1.2 and Corollary~1.3]{bbc} constructed infinitely many primitive triples of $3$-full numbers. They proved, assuming $abc$, that $A^\infty(k)=2$ for $k\ge4$. This still allows a finite collection of longer progressions. The distinction matters when small primes are exempted, as witnessed by the three-term progression $2,9,16$. In this paper we ask for an absolute classification and for an effective obstruction when the multiplicity condition fails.

A positive sum $a+b=c$ is \emph{primitive} if $\gcd(a,b)=1$. Any two of the three terms then have gcd one. Beal's conjecture concerns sums of three perfect powers with exponents at least three. The December 2026 manuscript of OpenAI~\cite[Theorem~1.1 and Corollary~7.3]{B} also treats primitive sums of three $3$-full terms. In its Corollary~7.3, at least two terms must each have a prime $p\ge5$ of order exactly three. Here and throughout, the order in an integer means its valuation. That result excludes three $4$-full terms outright. In a progression $u,v,w$, however, the sum $u+w=2v$ may have a term of order one at two. Moreover, its terms need not be perfect powers. We address both difficulties by returning to the local estimates behind the proof of Beal's conjecture.

\subsection{Main results}
Our hypotheses concern the proof method. The assertion of Beal
itself and the conclusion of Corollary~7.3 of~\cite{B} serve only as
background. Hypothesis~\ref{hyp:external} specifies the degree-twelve
comparison and local estimates used below. Its global input is the
specialization in~\cite[\S4.1]{B} of OpenAI's absolute spectral
height inequality and its extension to unrestricted weights at
nonrational marks~\cite[Theorems~2.1 and 3.3]{spectral}.
The scope statement in~\cite{lean} describes a distinct Lean proof
of Beal's assertion. It does not certify this spectral input.

All three theorems below and the global exclusions in
Section~\ref{sec:applications} are conditional on
Hypothesis~\ref{hyp:external}. In particular, a bound on the search
range is part of each classification proof. Propositions~\ref{prop:base}
and~\ref{prop:enhanced} verify the finite ranges independently of the
height comparison. The separate argument in
Proposition~\ref{prop:paper} bypasses both enumerations at higher
multiplicity. The final product estimate also has a distinct version
conditional only on rational $abc$.

\begin{theorem}\label{thm:sum}
Under Hypothesis~\ref{hyp:external}, the primitive positive sums $a+b=c$ with $a\le b$ and $abc$ fourth-full outside $S_0$ are precisely
\[
 (a,b,c)=(1,1,2),\quad(1,2,3),\quad(1,3,4),\quad(1,8,9).
\]
Under the same hypothesis, the subcase $v_3(abc)\notin\{1,2\}$ has an independent shorter proof and gives only $(1,1,2)$.
\end{theorem}

\begin{theorem}\label{thm:ap}
Under Hypothesis~\ref{hyp:external}, the complete list of increasing primitive three-term progressions of integers fourth-full outside $S_0$ is
\[
          (1,2,3),\qquad(2,3,4),\qquad(2,9,16).
\]
For all $k\ge4$ the maxima satisfy
\[
\begin{array}{c|ccc}
 S & \varnothing\text{ or }\{2\}&\{3\}&\{2,3\}\\
 \hline
 A_S(k)&2&2&4\\
 A_S^\infty(k)&2&2&2
\end{array}
\]
The conclusion for $S\subseteq\{2\}$ uses only the shorter proof.
\end{theorem}

To quantify the effect of a prime that violates the multiplicity
condition, we attach to each positive integer $N$ the factor
\[
       F(N)=\prod_{\substack{p\ge5\\1\le v_p(N)\le3}}p^{\,4-v_p(N)}.
\]
It is the smallest positive multiplier that makes $N$ fourth-full outside $S_0$. Put
\[
 G=0.10729,\qquad \Delta=G-\frac1{12},\qquad \eta=\frac1{8\Delta}<5.218.
\]
All finite decimals in the paper are exact rationals. Logarithms are natural unless a base is indicated.

\begin{theorem}\label{thm:quant}
Assume Hypothesis~\ref{hyp:external}. Every primitive positive sum $a+b=c$ satisfies
\begin{equation}\label{eq:main}
 c<2^{b_0} F(abc)^\eta ,
\end{equation}
where $b_0$ can be taken from the following table.
\[
\begin{array}{c|ccc}
 &v_3(abc)=0\text{ or }\ge3& v_3(abc)=2&v_3(abc)=1\\
 \hline
 v_2(abc)=1&52&68&77\\
 v_2(abc)\ge2&41&58&66
\end{array}
\]
For an increasing primitive progression $u,v,w$ one has
\[
             w<2^{77.11} F(uvw)^\eta .
\]
\end{theorem}

\subsection*{Relation to earlier and concurrent work}
The uniformity in the common difference is essential. The work
on gaps in powerful progressions~\cite{EMW26} studies restrictions
on that difference, in particular at small gaps. Browning and
Verzobio~\cite{BrV} bound the number of primitive Campana points
of bounded height for sums of powerful numbers. A saving in such
a count allows isolated exceptional points. In the present problem even the primes $2$ and $3$ may occur to arbitrary orders
in a primitive sum. For example, if $v$ is odd, then $2v$ has
order one at two irrespective of the multiplicities of the odd
primes in $v$. A primitive progression of three terms therefore
need not give three full terms in the sum to which one applies
\cite[Corollary~7.3]{B}. The passage from the asymptotic length
in~\cite{bbc} to an absolute length here is conditional on the
height estimate. The classification with two exceptional primes
and the bound allowing a variable set of exceptional primes are
the parts used beyond the progression problem. In
Theorem~\ref{thm:sparse} we also keep track of repeated primes
across three products before taking the radical of the primitive
sum. This permits a larger common divisor even in the separate
argument under rational $abc$. Theorem~\ref{thm:nospread}
addresses a different limitation by allowing a bounded least
factor and unbounded spread. The distinction between two and
three follows from an optimal radical estimate with a fixed
minimum of two.

\subsection{Proof strategy and dependencies}
The argument uses a degree-twelve cover of the projective line. Its leading height coefficient $1/12$ lies below the local rate $G$ at a prime occurring four times. We quantify the discrepancy for smaller multiplicities, keeping the contribution of the primes two and three bounded regardless of their orders. The resulting search has four additional ranges beyond the case relevant to Erd\H{o}s. A separation according to the term divisible by two and the term divisible by three makes these ranges accessible to exact integer arithmetic.

\section{The degree-twelve cover and the height comparison}\label{sec:dep}
We first record the specific comparison used throughout and the local operations needed to apply it. All auxiliary fields in the comparison may be taken large enough to contain every mark over the input. For a finite place $\nu\mid p$ of the auxiliary field $E$, write $v$ for its valuation normalized by $v(p)=1$, and $n_\nu=[E_\nu:\mathbb Q_p]/[E:\mathbb Q]$. Thus $\sum_{\nu\mid p} n_\nu=1$. We use only inequalities uniform in $\nu$.

For a primitive sum $a+b=c$ one can choose any one of $a,b,c$ as the measured positive term $A$ and assign signs to the remaining terms $B,C$ so that $A=B+C$. Put
\[
 M=c=\max(A,|B|,|C|),\quad H=\log M,\qquad
 (\alpha,\beta,\chi)=(A,|B|,|C|)/M.
\]
Choose a primitive cube root $\zeta$ of unity and $i^2=-1$. The twelve marks on the cover $X$ of~\cite[(3.1)--(3.2)]{B} come from
\begin{equation}\label{eq:cover}
 t^4=-B/C,\qquad U^3=r=i\frac{1+t}{1-t},\qquad
 P_U=[1-U:\zeta-\zeta^2 U].
\end{equation}
Each fourth root determines three points. A \emph{mark} is one
such point $P_U$ on the projective line. The six distinguished
lines $P_\omega$ for $\omega^6=1$ are called flags. They are short
if $\omega^3=1$ and long if $\omega^3=-1$. For a unimodular integral
basis $(\mathbf a,\mathbf b)$ with $\mathbf a$ on the flag,
the contact of a mark $[\mathbf a+s\mathbf b]$ with that flag is
$v(s)$ when $s$ is integral. A local chart of a mark has coordinates $[1:s]$ or $[s:1]$ with $v(s)\ge0$, allowing a unimodular integral change of basis. Write
\[
 b_2=\min(v(1+t),v(1-t))-\min(0,v(t)).
\]
The correction $\delta_\nu$ is $b_2/3$ at two, $\min(1/2,v(1-U))$ at three when $v(U)\ge0$, and zero otherwise. In particular $\delta_\nu\ge0$. The test on $X$ uses two layers for frequencies in $[1,4)$,
with measure $dz/z^2$ and total mass $3/2$ counting both layers.
For a given place and mark, one fixes a basis and a single
nonnegative weight for all frequencies. Only the six flags can
receive positive weight, at finitely many places. Write $g_\nu$
for any admissible lower bound on the integrated local contribution
after subtracting the flag charge and dividing by this mass, in
units of $\log p$ as in~\cite[(4.2)]{B}. The bounds allowed below
are specified as part of the hypothesis. A bar denotes the
arithmetic mean over all twelve marks. The target, fixed for all marks, is $\gamma_\nu=Gv(A)$. The local loss is
\[
             \lambda_\nu=\gamma_\nu-\overline{g_\nu+\delta_\nu}.
\]
In using an upper bound on $\lambda_\nu$ we require the existence of admissible tests attaining at most that loss. Write $\mathbb C_p$ for the completion of an algebraic closure of
$\mathbb Q_p$ and $\mathcal O_{\mathbb C_p}$ for its valuation ring.
The first-order coefficient $\partial$ below is the one in~\cite[\S4.3]{B}. For clarity, if $\langle u\rangle$ is a choice of multiplicative lift, $\xi=p-\langle p\rangle$ and $\tilde u$ is the algebraic lift, it is specified by $\tilde u=\langle u\rangle+\xi\partial u$ in the first-order quotient modulo $\xi^2$. The rules needed for it are listed below.

\begin{hypothesis}[External comparison and local estimates]\label{hyp:external}
We assume the following specializations of~\cite{B}. Part (i)
is the global comparison. Parts (ii)--(iv) specify the local choices
we require, simultaneously at the different places.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item For each ordering, \cite[Lemmas~3.1--3.2, (4.4)--(4.6) and Lemma~7.2]{B} give
\begin{equation}\label{eq:height}
 G\log A<
 \frac H{12}+0.368+\frac14\log3-0.31891
 +\sum_p\sum_{\nu\mid p}n_\nu\lambda_\nu\log p.
\end{equation}
Indeed $\sum_p v_p(A)\log p=\log A$. The constant $-0.31891$
bounds the scalar term in~\cite[(4.4)]{B}. To identify the real term,
put $s_0=\beta+\chi$, $q_0=2(\sqrt\beta+\sqrt\chi)$,
$x_\pm=s_0\pm\sqrt{s_0^2-\alpha^2}$. For $y\ge0$ let $Z(y)$
be the positive root of $Z^3=3yZ+q_0$, unique since $Z^2-q_0/Z$
is strictly increasing for $Z>0$. Then the archimedean contribution
$R_X^*(\alpha,\beta,\chi)=\tfrac14\sum_\pm\log Z(x_\pm^{1/3})$
is bounded above by $0.368$ for $\alpha=1$ and by $0.3652$ for
$\alpha<1$. The proof of those real inequalities in~\cite[Lemma~7.2]{B} only uses that the largest magnitude is the sum of the other two. The nonrationality of every mark follows in the cited comparison from Lemma~3.1 for $X$, with no requirement that $A$ be smallest.
\item We use the first-order rules of~\cite[Lemma~4.1]{B}. Compatible lifts give the product rule, and changing the lifts changes $\partial\log u=(\partial u)/u$ by an integral element. For any polynomial relation $Q(\mathbf u)=0$ over $\mathbb Z_p$ on integral inputs, $\sum Q_j(\mathbf u)\partial u_j$ is integral, where $Q_j$ is the partial derivative with respect to its $j$th variable. In a tame field $v(\partial\log u)\ge-1$ for $u\ne0$, and $v(\partial u)\ge-1+1/e$ for integral $u$ in ramification index $e$. For an unramified unit $w$, $\partial\log(p^m w)\equiv m/p$ modulo integral elements.
\item At weight zero, an integral chart with $v(\partial s)\ge-\ell$, $\ell\ge0$, admits the gains of~\cite[Lemma~5.2]{B},
\begin{equation}\label{eq:zero}
 g_\nu\ge
 \begin{cases}
 -\ell/2 & p\ge5,\\
 \min(0,1/3-\ell/2) & p=2,\\
 -L_3(\ell) & p=3,
 \end{cases}
 \qquad L_3(\ell)=5\ell/18+\max(0,(2\ell-1)/9).
\end{equation}
At a flag the data are the lower bounds on $v(s)$ and
$v(\partial s)$ in its integral chart. For positive contact we use the isolated increment bound of~\cite[Lemma~5.1]{B}. Increasing the contact and first-order lower bounds together by one, from $(1,0)$ to $(2,1)$ in the same flag chart, allows gains of at least $0.30977$ on a short flag and $0.15530$ on a long flag, starting with the zero test. The weights for these increments
are $0.48$ and $0.37$, respectively~\cite[(5.4)]{B}.
\item For $p\ge5$ the all-unit and order-$\ge3$ estimates are those of~\cite[Lemma~5.3]{B}. For the primes two and three at the orders in their stated ranges we use~\cite[Lemmas~6.2 and 6.5]{B}. More explicitly the
imported rows below are the cases $m=0$ and $m\ge3$ in
Lemma~\ref{lem:good}, the case $m\ge3$ in Lemma~\ref{lem:two}
and all columns except $n=1$ in Lemma~\ref{lem:three}. Each is a local estimate, so invoking one at a place imposes no lower bound on the orders at other places.
\end{enumerate}
\end{hypothesis}

The proof has three parts. Section~\ref{sec:local} treats orders that lie outside the quoted local estimates. Section~\ref{sec:height} combines the resulting losses and proves Theorem~\ref{thm:quant}. The two finite verifications in Section~\ref{sec:finite} establish Theorem~\ref{thm:sum}. The shorter route uses only primes $p\ge5$ of order at least four, the unmeasured case at two and the rational part of the cited Lemma~6.5. Section~\ref{sec:applications} passes to progressions and other equations by elementary reductions.

\section{Local estimates at small multiplicities}\label{sec:local}
Assume Hypothesis~\ref{hyp:external}. At any prime away from three the matrix defining $P_U$ has unramified entries and unit determinant $\zeta-\zeta^2$. Thus if $V$ is either $U$ or its reciprocal, chosen to be integral, each lower bound $d\le0$ for $v(\partial V)$ passes to $v(\partial s)$ in a suitable integral chart. Indeed, after rescaling the row by $1/U$ when necessary, at least one coordinate is a unit. The polynomial rule for the relation defining the ratio of the two coordinates gives the assertion. At three the determinant has valuation $1/2$ and requires separate treatment.

\subsection{Orders at primes greater than three}
At a prime of good reduction only a deficit in multiplicity can cost
height. The next bound charges one eighth of a logarithmic prime
factor for each missing unit of multiplicity. Its linear dependence
on the deficit explains the exponents in $F$.

\begin{lemma}\label{lem:good}
Let $p\ge5$ and $m=v_p(abc)$. At each place over $p$ one may take
\[
 \lambda_\nu\le
 \begin{cases}
 (4-m)/8&1\le m\le3,\\
 0&m=0\ \text{or}\ m\ge4.
 \end{cases}
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:good}]
If $m=0$, all terms are units. For $m\ge3$, when $p\mid BC$ the last row for $X$ in~\cite[Lemma~5.3]{B} gives gain at least $-\max(0,4-m)/8$ against target zero. When $p\mid A$ and $m\ge4$ the gain is at least $4G+(m-4)T$, where
\[
 T=\frac{0.30977+0.15530}{4}=0.1162675>G.
\]
At $m=3$ in $A$ it is at least $3(0.10009)$, leaving a loss of at most $3(G-0.10009)<1/8$.

Let $m=1$ or $2$. All root extractions in~\eqref{eq:cover} lie in a tame extension, since roots of unity of orders three and four lie in an unramified extension and the successive root degrees divide four and three. If $p\mid BC$, choose $T_0=t$ or $1/t$ of valuation $m/4$. Then $r=\pm i(1+T_0)/(1-T_0)$, and $v(\partial T_0)\ge m/4-1$. The denominator and $3U^2$ are units. The same lower bound passes to the chart, so~\eqref{eq:zero} gives the asserted loss.

If $p\mid A$, the four values of $t$ have depth $m$ from $1,-1,i,-i$, respectively. This follows by factoring $t^4-1=-A/C$, since the four reductions are distinct. In the half over $\pm1$, the integral choice of $V$ has valuation $m/3$, giving a gain of at least $-(1-m/3)/2$ per mark at zero weight. Over the other two roots, $r$ is at depth $m$ from a sign. The three cube roots of that sign have distinct reductions, and the change of coordinates has unit determinant. Hence each mark has contact $m$ with the corresponding flag. More explicitly, in the flag chart $P_U=[\mathbf a+s\mathbf b]$ with $\mathbf a$ the primitive flag and $(\mathbf a,\mathbf b)$ a unimodular basis, $v(s)=m$ and $v(\partial s)\ge m-1$. One quarter of the marks has short flags and one quarter long flags~\cite[\S3.1 and proof of Lemma~5.3]{B}. At $m=1$ use weight zero on both quarters. At $m=2$ apply the increment in Hypothesis~\ref{hyp:external}(iii) to both. Thus the losses for $m=1,2$ respectively are bounded by
\[
 G+\frac16<\frac38,\qquad
 2G+\frac1{12}-T<\frac14 .
\]
\end{proof}

\subsection{The dyadic place}
Exactly one term is even. The loss depends on whether that term is
$A$ or one of $B,C$, because only $A$ contributes to the target.
We keep these alternatives separate so that the ordering can be
chosen after the local estimates are known.

\begin{lemma}\label{lem:two}
Let $m=v_2(abc)$. If $A$ is odd, the losses for $m=1,2,3$ and $m\ge4$ are bounded, respectively, by
\[
           \frac{13}{24},\quad\frac16,\quad\frac7{24},\quad\frac16 .
\]
If $A$ is even, the loss is at most $G+1/3$ for $m=1$ and at most $1/6$ for $m\ge3$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:two}]
The bounds for $m\ge3$ are contained in~\cite[Lemma~6.2]{B}. In particular the bound there for $A$ even, $3G-1/6$, is smaller than $1/6$. We will avoid measuring an even term of order two.

When $A$ is odd take $T_0=t$ or $1/t$ of valuation $m/4$. Since $T_0^4$ is rational and $v(T_0^4)=m$, the rule for compatible lifts gives
\[
 4\partial\log T_0=\partial\log(T_0^4)\equiv m/2
                     \pmod{\mathcal O_{\mathbb C_2}} .
\]
Consequently $v(\partial T_0)\ge-11/4$ for $m=1$ and $v(\partial T_0)\ge-3/2$ for $m=2$. Both $1\pm T_0$ are units. In $r=\pm i(1+T_0)/(1-T_0)$, the coefficient of $\partial T_0$ modulo integral error is $\pm2i/(1-T_0)^2$. Since the relation $i^2=-1$ gives $v(\partial i)\ge-1$, we obtain $v(\partial r)\ge-7/4,-1$ in the two cases. These bounds pass to $U$ and to the integral chart. The target is zero and~\eqref{eq:zero} gives the required losses.

Suppose instead that $A$ is even and $m=1$. In this case $t$ is a unit. The four factors of $t^4-1$ each have valuation $1/4$. Indeed, the smallest of their valuations is at most $1/4$ and the pairwise distances of the four roots have valuation at least $1/2$. Thus $b_2=1/4$, $r$ is a unit, and $v(r+i)=v(2i/(1-t))=3/4$. As $t^4$ is a rational unit, $v(\partial t)\ge-2$. Apply the polynomial rule to $(1-t)r=i(1+t)$ to obtain
\[
          (1-t)\partial r-(r+i)\partial t-(1+t)\partial i
                   \in\mathcal O_{\mathbb C_2}.
\]
This gives $v(\partial r)\ge-3/2$ even after division by the nonunit $1-t$. Taking $\ell=3/2$ in~\eqref{eq:zero} and retaining $b_2/3=1/12$ gives
$\lambda_\nu\le G+5/12-1/12=G+1/3$.
\end{proof}

\subsection{The prime three}
Here the two primitive cube roots coalesce on reduction. A bound for
a coordinate before the change of basis need not be sharp after the
change. We keep the common factor of the two coordinates in the
height correction, then estimate the derivative of their ratio.

\begin{lemma}\label{lem:three}
For $n=v_3(abc)$ one may take the following upper bounds on $\lambda_\nu$.
\[
\begin{array}{c|ccc}
 &n=0\text{ or }n\ge3&n=2&n=1\\\hline
 3\nmid A&5/36&7/18&37/72\\
 3\mid A&5/36&7/18&G+11/36
\end{array}
\]
where $37/72=5/36+3/8$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:three}]
The first column is the rational estimate of~\cite[Lemma~6.5]{B}. The second follows from the Eisenstein estimate there. Indeed the input integers remain relatively prime in $\mathbb Z[\zeta]$ by B\'ezout, and the order at $\rho=\zeta-\zeta^2$ is twice the rational order. The normalized valuation remains $v(3)=1$.

For $n=1$, take $V=U$ or $1/U$ integral. If $V$ does not reduce to one, the chart given by the ratio of the second to the first coordinate in~\eqref{eq:cover} has
\begin{equation}\label{eq:threechart}
 v(\partial s)\ge\min\{-1/2,v(\partial V)+1/2\}.
\end{equation}
Indeed, the coefficient of $\partial V$ has numerator $\pm\rho$ and unit denominator, and the first-order coefficients of $\zeta$ and $\zeta^2$ have valuation at least $-1/2$ by tameness. This is~\cite[(6.2)]{B}.

If $3\nmid A$, choose $T_0=t$ or $1/t$ with $v(T_0)=1/4$. The fourth root lies in a tame extension, so $v(\partial T_0)\ge-3/4$. As $i$ is unramified, $v(\partial r)\ge-3/4$. The reduction of $r$ is $\pm i$, so the unit $U$ does not reduce to one. From $U^3=r$ we get $v(\partial U)\ge-7/4$. Equations~\eqref{eq:threechart} and~\eqref{eq:zero} give a loss at most $L_3(5/4)=37/72$.

If $3\mid A$, the four values of $t$ lie in an unramified extension and are at depth one from the four roots of unity by simple-root lifting. Consider the following portions of the fibre.
\begin{enumerate}[label=\textnormal{(\alph*)}]
\item Over $1,-1$, the value $V^3$ lies in an unramified field with valuation one. Hence $v(\partial\log V)\ge-2$, so $v(\partial V)\ge-5/3$. The chart~\eqref{eq:threechart} allows $\ell=7/6$, costing at most $L_3(7/6)=17/36$.
\item Over $i$, the value $r$ is an unramified unit reducing to $-1$, so $U$ reduces to $-1$ and $v(\partial U)\ge-1$. We may use $\ell=1/2$ at cost $5/36$.
\item Over $-i$, we have $v(r-1)=1$, since the fractional linear transformation has unit determinant and unit denominator there. Among the three factors of $U^3-1$ the minimum valuation is at most $1/3$ and the pairwise distances of the roots have valuation $1/2$. Thus all three factors have valuation $1/3$. In particular the correction is $\delta_\nu=1/3$. The quotient
\[
 s=\frac{\zeta-\zeta^2U}{1-U}=\zeta^2+\frac{\rho}{1-U}
\]
is integral and $v(s-\zeta^2)=1/6$. Again $v(\partial U)\ge-1$. Apply the polynomial rule to $(1-U)s=\zeta-\zeta^2 U$ to get
\[
 v((1-U)\partial s)\ge
      \min(0,1/6-1,-1/2)=-5/6 .
\]
It follows that $\ell=7/6$ suffices. This argument accounts for the nonunit denominator independently of~\eqref{eq:threechart}.
\end{enumerate}
The respective shares are $1/2,1/4,1/4$. Averaging and adding the target gives
\[
 \lambda_\nu\le G+\frac14
   \left(3\cdot\frac{17}{36}+\frac5{36}-\frac13\right)
       =G+\frac{11}{36}<\frac{37}{72} .
\]
\end{proof}

\section{An explicit height bound}\label{sec:height}
Continue to assume Hypothesis~\ref{hyp:external}. We now sum the local losses. The ordering used at two must be fixed
globally, so we first choose a single term to measure and bound the
resulting change at the real place. All remaining losses away from
two and three then combine into one logarithm.

\begin{proof}[Proof of Theorem~\ref{thm:quant}]
Write $m=v_2(abc)$ and $n=v_3(abc)$. When $m=1$ or $m\ge3$, measure $A=M$. For $m=2$, measure the larger odd term. If the largest term is even, the two odd terms sum to it, so in every case with $m=2$ we have $A\ge M/2$. Moving $G\log(A/M)$ to the right in~\eqref{eq:height} therefore costs at most $G\log2$. Lemma~\ref{lem:two} absorbs this into the bound $7/24$ on the coefficient of $\log2$, since $1/6+G<7/24$.

Put $c_2=13/24$ for $m=1$ and $c_2=7/24$ otherwise. Take $c_3=5/36,7/18,37/72$ in the order of the columns of Theorem~\ref{thm:quant}. Lemmas~\ref{lem:good} and~\ref{lem:three} now give
\begin{equation}\label{eq:aggregate}
 \Delta H<0.368-0.31891+(1/4+c_3)\log3+
              c_2\log2+\frac18\log F(abc).
\end{equation}
The constant part divided by $\Delta\log2$ is strictly below each corresponding entry of
\[
 \begin{array}{c|rrr}
          & n=0\text{ or }\ge3 & n=2 &n=1\\\hline
 m=1&51.30&67.84&76.11\\
 m\ge2&40.86&57.40&65.67
 \end{array}
\]
where the entries are strict upper bounds. To see the rounding
explicitly, for $x=2,3$ set $y=(x-1)/(x+1)$. Integration of the
geometric series for $2/(1-y^2)$ gives
\[
 0<\log x-2\sum_{j=0}^{50}\frac{y^{2j+1}}{2j+1}
 \le \frac{2y^{103}}{103(1-y^2)}.
\]
In the numerator of~\eqref{eq:aggregate} take the upper endpoints
for the positive logarithmic terms, and in $\Delta\log 2$ take
the lower endpoint. Taking ceilings gives~\eqref{eq:main}.

For the progression put $g=\gcd(u,w)$, which divides $2$ since $\gcd(u,v)=1$ and $u+w=2v$. The normalized sum $u/g+w/g=2v/g$ is primitive, and $F$ of its product is $F(uvw)$, since its prime orders at $p\ge5$ agree exactly. Its maximum $2v/g$ is at least $w/2$. Applying the preceding numerical table to this sum, with largest entry $76.11$, gives the claimed progression estimate.
\end{proof}

\begin{lemma}\label{lem:sharper}
If $m=v_2(abc)=1$, $n=v_3(abc)=1$ and $F(abc)=1$, the upper bound on $\log_2 M$ can be taken to be $65.21$, $69.43$ or $71.89$ according as $\gcd(M,6)$ is $6$, $3$ or $2$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:sharper}]
Use $A=M$ throughout. In~\eqref{eq:aggregate}, replace $c_2$ by $G+1/3$ if $2\mid M$ and $c_3$ by $G+11/36$ if $3\mid M$. These are the measured cases of Lemmas~\ref{lem:two} and~\ref{lem:three}. Division by $\Delta\log2$ gives the displayed bounds.
\end{proof}

\subsection{A surplus at large orders and a proof without enumeration}
The target in~\eqref{eq:height} leaves a positive margin at measured
primes of order above four. Set
\[
 \sigma=0.1162675-G,\qquad
 E(A)=\prod_{p\ge5}p^{\max(0,v_p(A)-4)}.
\]
In the next inequality $B_{mn}$ denotes the corresponding decimal
entry $51.30,\ldots,65.67$ in the proof of
Theorem~\ref{thm:quant}, before rounding to an integer.
For any measured term $A$ with $v_2(A)\ne2$,
\begin{equation}\label{eq:surplus}
 \log_2 M < B_{mn}+\eta\log_2 F(abc)
   +\frac G\Delta\log_2(M/A)-\frac{\sigma}{\Delta}\log_2 E(A).
\end{equation}
Indeed for $p\ge5$ dividing $A$ to order $j\ge4$ the gain in the
proof of Lemma~\ref{lem:good} is at least
$4G+(j-4)(G+\sigma)$. Thus its loss is at most $-(j-4)\sigma$.
Use the same small-prime bounds as in~\eqref{eq:aggregate}, without
charging for the change of ordering until the ratio $M/A$ is known.

\begin{proposition}\label{prop:paper}
Under Hypothesis~\ref{hyp:external}, the four sums in
Theorem~\ref{thm:sum} are the only ones when every prime at least
five in $abc$ occurs to order at least $19$. More generally, impose
that threshold only at five and seven. At each prime $p\ge11$
dividing $abc$ to order $j$, it suffices that
\[
                 p^j>2^{65.67},\qquad p^{j-4}\ge2^{28}.
\]
For example the order may be $18$ at thirteen, $17$ at seventeen,
or $7$ at $1009$. In the uniform range the
classification, the progression statement for $k\ge19$ and the
corresponding denominator statement at threshold $37$ require
neither of the enumerations in Section~\ref{sec:finite}.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:paper}]
First exclude primes $p\ge11$ under the more general assumptions.
The uniform bound $j\ge19$ implies both displayed inequalities
because $19\log_2 11>65.67$. All terms are fourth-full outside
$S_0$. If such a $p$ occurs then $\log_2 M>65.67$; hence the
decimal table forces $m=1$, $n=1$ or $2$. The term $M$ is then
divisible by a prime at least five since $M>18$. Whether that
prime is five, seven, or larger, $\log_2 E(M)\ge28$.
Taking $A=M$ in~\eqref{eq:surplus} now gives
$\log_2 M<76.11-0.374\cdot28<65.67$, a contradiction.

Suppose a term has a prime factor at least five. It is now five or
seven. Then $M\ge5^{19}>2^{44}$ and $F(abc)=1$. For a measured term $A$ divisible by $p\ge5$ and
$v_2(A)\ne2$, \eqref{eq:surplus} yields
\begin{equation}\label{eq:paperbound}
 \log_2 M < B_{mn}+4.48\log_2(M/A)-15(0.374)\log_2 p .
\end{equation}
Here $G/\Delta<4.48$ and $\sigma/\Delta>0.374$.
The positive correction is at most $4.48$ if $A\ge M/2$, and below
$0.01$ whenever $A\ge M-36$. For the latter, use
$\log(1+x)\le x$ and $M>2^{44}$.

\smallskip\noindent\emph{The cases $n=0$ or $n\ge3$.}
For $m\ge2$ we already have $\log_2 M<40.86$. For $m=1$,
if $M$ is divisible by a prime at least five, take $A=M$.
Otherwise $M$ has to contain the power of three, as $M>2$.
The larger summand must then have a prime factor at least five,
since the other available small-prime factors give at most two.
Measure that summand. Either choice gives
$\log_2 M<51.30+4.48-15(0.374)(2.32)<44$.

\smallskip\noindent\emph{The cases $n=1,2$ and $m=1$.}
Every term supported on $2,3$ is at most $18$, so $M$ and at
least one summand have a prime factor at least five. Measure $M$,
obtaining $\log_2 M<63.10$. The primes five and seven occur in separate
terms. The third term is at most $18$. Measure the term containing
seven, which is at least $M-18$. If $n=2$ this gives
$\log_2 M<67.84+0.01-15(0.374)(2.80)<19\log_2 7$,
impossible. If $n=1$ the same bound with $76.11$ replacing $67.84$
gives $\log_2 M<60.42$. The two large terms are $u5^i,v7^j$ with
$i,j\ge19$, $j\le21$, and $u,v$ coprime divisors of six.
Their difference is at most six, so their base-two logarithms
differ by less than $0.01$. The following elementary comparison
rules this out. Write $L_p=\log_2 p$, and let $\|x\|_b$ be the
distance to the nearest multiple of $b$.
\[
\begin{array}{c|ccc}
 j&19&20&21\\ \hline
 \min_{f}\|jL_7+\log_2 f\|_{L_5}\ \text{exceeds}&.064&.157&.093\\
 \text{minimizing }f&1&1/6&1/2
\end{array}
\]
The nine entries to compare in each column use
$f\in\{1,2,3,6,1/2,1/3,1/6,2/3,3/2\}$.
For detail, take the following strictly lower endpoints and
increase each by $10^{-6}$ for an upper endpoint:
\[
 L_3>1.584962,\quad L_5>2.321928,\quad L_7>2.807354,\quad
 L_{11}>3.459431.
\]
They follow by the logarithm series above, using
$p=2^j(p/2^j)$ with $1\le p/2^j<2$. For instance at $j=20$ the
nearest multiple for $f=1/6$ is $23L_5$, and
$20L_7-1-L_3-23L_5>0.157$. For each other $f$, subtract
$\lfloor (jL_7+\log_2 f)/L_5+1/2\rfloor L_5$
and take the absolute value. The endpoints give the same nearest
integer on both sides in every column.

\smallskip\noindent\emph{The cases $n=1,2$ and $m\ge2$.}
Suppose at least two terms contain a prime at least five.
Then $M\ge7^{19}$. When $M$ contains such a prime, measure it unless
$v_2(M)=2$.
If $m=2$ and $M$ is even, the other terms are odd. When one of
them has no prime outside $S_0$, the other is at least $M-36$.
If both have such a prime, there would be three distinct primes
at least five when $M$ also contains one. We have already excluded this. Thus whenever $M$ has a prime at least
five we can measure a term within $36$ of $M$ with such a factor.
The bound $65.67+0.01-15(0.374)(2.32)<52.7<19L_7$ excludes this.

Consequently $M$ is supported on $2,3$ and is even, since
$3^n\le9$. Measure the larger odd summand. For $n=2$ the bound
$57.40+4.48-15(0.374)(2.32)<19L_7$ again suffices. For $n=1$ we get
$\log_2 M<57.2$. The summands are $u5^i,v7^j$ with $i,j\ge19$,
$j\le20$ and $uv\mid3$. Since $M=2^m\cdot3/(uv)$, we have
$m\ge3$. If $uv=1$, reduction modulo eight requires $i$ even
and $j$ odd, contradicting reduction modulo three.
If $v=3$, reduction modulo eight requires $i$ odd and $j$ even,
so $3\cdot7^{20}>2^{57.2}$. For $u=3$ the same parities are
necessary. But $2^m=3\cdot5^i+7^{20}$ implies $4\mid m$ by reduction
modulo five and $56<m<57.2$, a contradiction.

Finally suppose just one term contains a prime at least five.
It must be odd, since otherwise the other two terms are at most
nine each. The even term is the only other term that can exceed nine.
The two larger terms therefore differ by at most nine.
Measuring the odd one gives $\log_2 M<52.7$ as above, so its
prime outside $S_0$ is five with exponent $19\le i\le22$.
The two logarithms would give $\|i L_5+hL_3\|_1<0.01$
for some $h\in\{-2,-1,0,1,2\}$. The same endpoint calculation gives
\[
\begin{array}{c|cccc}
 i&19&20&21&22\\ \hline
 \min_h\|iL_5+hL_3\|_1\ \text{exceeds}&.053&.023&.069&.082\\
 \text{minimizing }h&-2&1&2&0
\end{array}
\]
This proves that no term has any prime factor outside $S_0$.

By primitivity one now has $1+1=2$ or $|2^m-3^n|=1$
with $m,n>0$. For $m=1,2$ direct substitution gives $n=1$.
For $m\ge3$, reduction modulo eight forces $3^n=2^m+1$
with $n$ even. The two powers of two $3^{n/2}-1,3^{n/2}+1$
differ by two and must be $2,4$. This gives $1+8=9$.
The progression and denominator assertions now follow by the
elementary reductions in Section~\ref{sec:applications}, since
$2v_p(abc)\ge37$ means $v_p(abc)\ge19$.
\end{proof}

\section{The finite classifications}\label{sec:finite}
For the remainder of this section let $m=v_2(abc)$ and $n=v_3(abc)$.
The two enumerations are finite arithmetic assertions. The reduction
to the indicated bounds uses Hypothesis~\ref{hyp:external} through
Theorem~\ref{thm:quant} and Lemma~\ref{lem:sharper}.

\subsection{A separate test for the ordinary progression problem}
When the order at three is zero or at least three, an odd term is
completely determined by its prime powers away from two. This gives
a smaller search for the ordinary progression problem, independent
of the larger searches in the next subsection.

\begin{proposition}\label{prop:base}
For $a+b=c<2^{56}$ with $a,b>0$, $\gcd(a,b)=1$, $F(abc)=1$ and $v_3(abc)\notin\{1,2\}$, the only sum is $1+1=2$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:base}]
Form the sorted set $\mathcal L$ of odd admissible integers below $2^{56}$. Starting from one, append prime powers in increasing order of the prime, using exponents at least three for $3$ and at least four for $p\ge5$. Every prime used is below $2^{14}$. Unique factorization gives an exhaustive generation with no repeats. For the two odd terms $u\le v$ the even term is either $w=u+v$ or $w=v-u$. In each branch count only $0<w<2^{56}$. The two remaining tests are
\[
                  w/2^{v_2(w)}\in\mathcal L,\qquad \gcd(u,v)=1.
\]
Indeed $\gcd(u,v)=\gcd(u,u+v)=\gcd(u,v-u)$, and the condition
on the odd part of $w$ imposes every required multiplicity.
For $u+v$ include the diagonal and stop as soon as $v\ge 2^{56}-u$.
For $v-u$ omit the diagonal and retain every larger $v$. Hence the
second row has exactly $\binom{37\,625}{2}$ pairs.
The computer-assisted enumeration gives $37\,625$ odd values and the following counts.
\[
\begin{array}{lrr}
\toprule
 \text{Even term}&\text{Pairs in range}&\text{Primitive matches}\\
\midrule
 u+v&652\,906\,244&1\\
 v-u&707\,801\,500&0\\
\bottomrule
\end{array}
\]
The single match is $u=v=1$. Equivalently, the odd entries of $\mathcal L$ are the values below the cutoff of $3^{3e}u^4v^5w^6z^7$ with $e\in\{0,1\}$ and positive odd $u,v,w,z$. The factor $3^{3e}$ accounts for the exceptional exponent three.
\end{proof}

For this subcase alone one can take $A$ to be the larger odd term at all dyadic orders. Then $A\ge M/2$, so the right side of~\eqref{eq:aggregate} with $F(abc)=1$ has $c_3=5/36$ and $c_2=13/24+G$ as a valid bound. This gives $\log_2 M<55.78$. Thus Proposition~\ref{prop:base} and the short argument establish the last assertion of Theorem~\ref{thm:sum} without the measured dyadic case or any treatment of order one at three.

\subsection{The two exceptional orders at three}
The valuations at two and three give a convenient partition of
the search. Let $\mathcal C$ consist of the fourth-full integers less than $2^{77}$ and prime to six. For an integer $b_0\le77$ and a tag $h$ supported on $2,3$, define
\[
 \mathcal L_{b_0}(h)=
 \begin{cases}
 \{hx:x\in\mathcal C,\ hx<2^{b_0}\},&4\nmid h,\\
 \{2^j hx:j\ge0,\ x\in\mathcal C,\ 2^jhx<2^{b_0}\},&4\mid h .
 \end{cases}
\]
Thus a factor $4$ in the tag means that the exact order at two can be anything at least two. Let $q=3^n$ with $n=1$ or $2$, and put $e=2$ if $m=1$, $e=4$ if $m\ge2$. Here $m=v_2(abc)$ as above. In the notation $(h_1,h_2;h_3)$ the five searches are
\begin{equation}\label{eq:patterns}
    (1,1;eq),\quad(1,e;q),\quad(1,q;e),\quad(q,e;1),\quad(1,eq;1).
\end{equation}
A pattern means that $a,b,c$ belong to the corresponding lists, with the order of $a$ and $b$ immaterial.

\begin{lemma}\label{lem:enum}
Under the hypotheses of Theorem~\ref{thm:sum}, if $n\in\{1,2\}$ then the patterns~\eqref{eq:patterns} are exhaustive with the following bounds. The five entries in each row specify the exponents $b_0$ in pattern order.
\[
 \begin{array}{cc|ccccc}
 \toprule
 n&m&1&2&3&4&5\\\midrule
 2&\ge2&58&58&58&58&58\\
 2&1&68&68&68&68&68\\
 1&\ge2&66&66&66&66&66\\
 1&1&66&71&72&77&77\\
 \bottomrule
 \end{array}
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:enum}]
Primitivity forces the entire power of two into one term and the entire power of three into one term. If these are the same term, the possible patterns are the first and fifth. Otherwise they are the second through fourth. With these prime powers removed, each term belongs to $\mathcal C$ by Theorem~\ref{thm:quant}. This theorem also gives all cutoffs except for the first three entries of the last row, where Lemma~\ref{lem:sharper} gives the asserted bounds, rounding upward with slack.
\end{proof}

\begin{proposition}\label{prop:enhanced}
The twenty finite searches with the explicit cutoffs in Lemma~\ref{lem:enum} yield exactly the following results. The pair count is taken after imposing $a+b<2^{b_0}$ and before testing membership of $a+b$ or coprimality.
\[
 \begin{array}{ccrrl}
 \toprule
 n&m&\text{Pairs in range}&\text{Primitive matches}&\text{Sum}\\
 \midrule
 2&\ge2&3\,672\,176\,670&1&1+8=9\\
 2&1&35\,958\,158\,910&0&\\
 1&\ge2&74\,564\,207\,871&1&1+3=4\\
 1&1&451\,809\,775\,207&1&1+2=3\\
 \midrule
 &&566\,004\,318\,658&3&\\
 \bottomrule
 \end{array}
\]
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:enhanced}]
Subtracting four repeatedly from any $f\ge4$ until the remainder
is one of $4,5,6,7$ expresses $f$ as a nonnegative combination of
these four exponents. Consequently
\[
 \mathcal C=
 \{u^4v^5w^6z^7<2^{77}:\ u,v,w,z\in\mathbb Z_{>0},\
                                      \gcd(uvwz,6)=1\}.
\]
Here the elements of the set are the products, with repetitions removed. Generation by four nested loops, truncating the product at each level, gives $568\,370$ distinct values. Form the three sorted lists $X,Y,Z$ for each pattern. For every pair $(x,y)\in X\times Y$, keeping only indices $i\le j$ when $X=Y$, test whether $x+y\in Z$. Retain exact matches satisfying $\gcd(x,y)=1$. The table records the result of this computer-assisted step.
Here is a precise counting convention and a way to check it.
Write $T=2^{b_0}$ and let $x_i,y_j$ be the increasing lists,
indexed starting at one. For each $i$ put
\[
 h_i=\#\{j:y_j\le T-1-x_i\},\qquad
 l_i=\begin{cases}i&X=Y,\\1&X\ne Y.\end{cases}
\]
The number in the third column is the sum of
$\max(0,h_i-l_i+1)$ over $i$ and the five patterns.
As $i$ increases, $h_i$ never increases. To count matches, form
$Z'=\{z-x_i:z\in Z,\ x_i<z<T\}$ for this row and intersect
$Z'$ with $\{y_j:l_i\le j\le h_i\}$. It suffices to test membership
by binary search in $Z$ for each sum. A residue or a projection
may reject a sum only when its image is absent from the image of
$Z$. Equality of the original integers and coprimality decide every
retained pair. These rules give the same result with or without
such preliminary filters.

For example, in the last row the five pattern counts in order are
\[
 3\,093\,828\,968,\quad 30\,317\,714\,449,\quad 38\,911\,868\,482,
 \quad 189\,753\,571\,301,\quad 189\,732\,792\,007 .
\]
The only match in this row has tags $(1,2,3)$ and all three
fourth-full parts equal to one. The unique even term and the unique
multiple of three determine the pattern of a primitive sum, so no
match can be lost by suppressing an interchange of its summands.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sum}]
The subcase following Proposition~\ref{prop:base} and Lemma~\ref{lem:enum} with Proposition~\ref{prop:enhanced} exhaust the possibilities for $v_3(abc)$. Direct substitution verifies primitivity and the stated multiplicity condition in all four cases.
\end{proof}

\section{Progressions, coefficients and elliptic curves}\label{sec:applications}
The four sums have several interpretations. For progressions we must
restore an integral midpoint. For equations with coefficients we
must check which primes survive division by the common divisor.
For elliptic curves the issue is cancellation in a denominator.
In each application the information needed is the valuation at a
prime outside $\{2,3\}$.

\subsection{Exact lengths and the role of the common divisor}
Normalizing the endpoints is reversible once the parity of their
sum is known. This also accounts for the constant progression
associated with $1+1=2$.

\begin{proof}[Proof of Theorem~\ref{thm:ap}]
For a primitive progression $u<v<w$, normalize the sum to $a=u/g$, $b=w/g$, $c=2v/g$ with $g=\gcd(u,w)\in\{1,2\}$. Indeed, writing the common difference
as $d$, we have $\gcd(u,w)=\gcd(u,2d)=\gcd(u,2)$.
This preserves every order outside $S_0$. Conversely, a primitive sum with $a<b$ gives exactly one primitive progression. For even $c$ it is $(a,c/2,b)$, and for odd $c$ it is $(2a,c,2b)$. Indeed the parity of $c$ prescribes the smallest scaling making the center integral, and any larger scaling destroys primitivity. The four sums of Theorem~\ref{thm:sum} thus give one constant triple and the three progressions stated.

Any consecutive block of a primitive progression has the same common difference and is primitive. The only overlap of two listed triples matching their final and initial pairs is $(1,2,3)$ followed by $(2,3,4)$. No third triple can follow. The progression $(1,2,3,4)$ works for every $k$ outside $S_0$. Every listed triple contains a three-adic order of one or two and a dyadic order of one. Thus excluding either exceptional prime from $S_0$ eliminates all triples. For the dyadic exemption alone, the shorter proof gives $a=b$ directly. Finally, $(1,j^k)$ for $j\ge2$ supplies infinitely many primitive pairs even for $S=\varnothing$.
\end{proof}

The assumption on the common divisor can also be quantified. The next bound is effective under the same input. The comparison with the asymptotic $abc$ bound in~\cite[Theorem~1.1]{bbc} concerns explicitness and the exemptions at $2,3$. For example their exponent for ordinary fourth-full triples is larger.

\begin{corollary}\label{cor:gcd}
Assume Hypothesis~\ref{hyp:external}. Let $u<v<w$ be a progression of $k$-full integers outside $S_0$, where $k\ge4$, and let $g=\gcd(u,v,w)$. Then
\[
             g>\left(w\,2^{-77.11}\right)^{(k-1)/(k-1+3\eta)}.
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:gcd}]
In the primitive triple $(u',v',w')=(u,v,w)/g$, an odd prime can divide at most one term, since any common odd divisor of two terms divides the third. If $p\ge5$ occurs to order $j=1,2,3$ in the product, then $v_p(g)\ge k-j$. Since $(4-j)/(k-j)\le3/(k-1)$, it follows that $F(u'v'w')\le g^{3/(k-1)}$. Apply the progression bound of Theorem~\ref{thm:quant} to $w'=w/g$ and rearrange.
\end{proof}

\subsection{A coefficient form of the sum classification}
A coefficient supported on two and three changes only the valuations
that the classification leaves free. The point to check is that
normalization does not remove any other prime.

\begin{corollary}\label{cor:twist}
Assume Hypothesis~\ref{hyp:external}. Let $d_1,d_2,d_3$ be positive integers supported on $S_0$ and $i,j,k\ge4$. If
\[
                d_1x^i+d_2y^j=d_3z^k,\qquad
                x,y,z\in\mathbb Z_{>0},\quad\gcd(x,y,z)=1,
\]
then $x,y,z$ are supported on $S_0$. After dividing the three terms by their gcd one obtains a sum from Theorem~\ref{thm:sum}. In particular, for coprime positive $x,y$, the equation $x^i+y^j=2^\alpha3^\beta z^k$ with $\alpha,\beta\ge0$ forces $x=y=z=1$, $\alpha=1$, $\beta=0$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:twist}]
A prime outside $S_0$ in two terms would divide all three bases, so the common divisor is supported on $S_0$. The normalized terms are fourth-full outside $S_0$ and the four listed sums have no prime factor outside $S_0$. In the special case the common divisor is one and all three powers are at most nine. The smallest nontrivial fourth power is sixteen.
\end{proof}

\subsection{A denominator criterion for full rational two-torsion}
The Legendre parameter of a curve with three rational roots gives
a primitive sum after ordering the roots. The denominator of $j$
then records twice the valuation of each term at every odd prime
that divides it.

\begin{corollary}\label{cor:j}
Assume Hypothesis~\ref{hyp:external}. Let $E/\mathbb Q$ be an elliptic curve with full rational two-torsion. In lowest terms, the denominator of its $j$-invariant is $8$-full outside $S_0$ if and only if
\[
 j(E)\in\left\{1728,\ \frac{21952}{9},\
              \frac{35152}{9},\ \frac{1556068}{81}\right\}.
\]
In all other cases some prime $p\ge5$ has $v_p(j(E))\in\{-2,-4,-6\}$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:j}]
Complete the square in a Weierstrass equation. The three roots of the resulting cubic are distinct rational numbers $e_1<e_2<e_3$ because the nonidentity points of order two are rational. Sending $e_1,e_3$ to $0,1$ by an affine change of variable gives a quadratic twist of the Legendre curve with parameter $t=(e_2-e_1)/(e_3-e_1)$. The twist does not change $j$. Write $t=a/c$ in lowest terms and put $b=c-a$, so $a+b=c$ is a positive primitive sum. The Legendre formula~\cite[p.~87]{hus} yields
\[
 j(E)=\frac{256(1-t+t^2)^3}{t^2(1-t)^2}
      =\frac{256(a^2+ab+b^2)^3}{(abc)^2}.
\]
For any prime dividing $a,b$ or $a+b$, the numerator factor $a^2+ab+b^2$ is nonzero modulo that prime, by coprimality. Thus for $p\ge5$ the exact order in the denominator is $2v_p(abc)$. Now apply Theorem~\ref{thm:sum}, using symmetry in $a,b$. Evaluating at $t=1/2,1/3,1/4,1/9$ gives the four displayed values, and these Legendre curves also prove attainability. No assertion on the number of rational twists is needed.
\end{proof}

The threshold eight in Corollary~\ref{cor:j} uses the evenness of the denominator orders outside two. The same conclusion holds with threshold seven. The example
$919^3-271^3=2^3 3^5 73^3$ recorded by Browkin and Brzezi\'nski~\cite[Remark~6]{BB} and used
in~\cite[\S1.1]{B} yields a Legendre parameter $271^3/919^3$ with denominator of $j$ sixth-full outside $S_0$ and with a factor $73$ in that denominator. Thus the conclusion fails at threshold six. The numerical example also shows that Theorem~\ref{thm:sum} fails for third-full inputs outside $S_0$.

\subsection{Products of small spread}
Sikora~\cite[Conjectures 1 and 2]{Sik} studies products $V$ of
$d_V$ positive integers with smallest factor $b_V$ and spread $s_V$,
the difference of the largest and smallest factors. Put
$\theta_V=(1+s_V)/d_V$. His Theorem 12 deduces the first conjecture
from $abc$. Here we give an effective bound in part of its range
using Theorem~\ref{thm:quant}, and an exclusion for the second
conjecture which permits simple prime factors in the product.

We call $d_V$ the degree of the chosen product. Write
$\operatorname{rad}(V)=\prod_{p\mid V}p$, with empty product one.
For $V>0$ let $R(V)$ denote the product of its distinct prime
factors at least five.
\begin{lemma}[Radical and spread]\label{r6:spread}
Suppose $t\ge2$ and $V^{1/d_V}\le t$. Then
\begin{equation}\label{eq:radprod}
                 R(V)\le t^{2(s_V+1)} .
\end{equation}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:spread}]
Put $s=s_V$. All the factors lie in an interval
of $s+1$ integers bounded by $t+s$. For $s\le t$ the product of the
distinct factors is at most $(2t)^{s+1}\le t^{2(s+1)}$.
For $s>t$ use $\prod_{p\le u}p\le4^u$. For completeness, prove this
last bound by induction on $\lfloor u\rfloor$. An even integer
larger than two adds no new prime, and for $2a+1\ge3$ the primes
strictly above $a+1$ through $2a+1$ divide $\binom{2a+1}{a}<4^a$,
by symmetry of the two middle terms in the binomial expansion.
The initial cases are immediate. Omitting two and three gives
$R(V)\le4^{s+t}/6$. For $2\le t\le s$ the function
$2(s+1)\log t-(s+t)\log4+\log6$ is increasing and is positive
at two. Hence $4^{s+t}/6\le t^{2(s+1)}$ in the remaining range.
\end{proof}

\begin{corollary}[An exclusion in Sikora's second question]\label{cor:sik}
Assume Hypothesis~\ref{hyp:external}. Let $x,y$ be coprime positive
integers with $\max(x,y)\ge2$, and $n,m\ge d$. Neither
$x^n+y^m$ nor $|x^n-y^m|$ is a product of degree $d$ and spread
$s$ if
\[
                   d\ge77+6\eta(s+1).
\]
In particular $d\ge77+32(s+1)$ suffices.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:sik}]
Let $V$ be the proposed product, $M=\max(x^n,y^m,V)$ and
$t=M^{1/d}\ge2$. The three terms give a primitive sum with maximum
$M$. The first two have all positive prime orders at least four.
Thus Theorem~\ref{thm:quant} and~\eqref{eq:radprod} give
\[
         t^d=M<2^{77}R(V)^{3\eta}
             \le 2^{77}t^{6\eta(s+1)}
             \le t^{77+6\eta(s+1)},
\]
a contradiction. The spread in this corollary satisfies
$1/n+1/m+(1+s)/d<1$, as in the stated conjecture.
\end{proof}

\begin{corollary}[Effective finiteness for three products]\label{cor:sik1}
Assume Hypothesis~\ref{hyp:external}. Fix positive integer coefficients $A,B,C$, independent of the earlier ordering,
real $Q\ge1$, $K\ge0$, and $0<f<1/(6\eta+1)$, for example $f=1/33$.
Let $AX+BY=CZ$ with $X,Y,Z$ positive products satisfying
\[
 \theta_X+\theta_Y+\theta_Z\le f,\qquad
 \frac{\gcd(X,Y)}{\operatorname{rad}(\gcd(X,Y))}\le Q .
\]
Assume $s_V\le K$ only for those $V\in\{X,Y,Z\}$ whose smallest
factor is one. Put $C_K=4^{1+K}$ and $M=CZ$. Then
\[
 M^{1-(6\eta+1)f}
       < 6\cdot 2^{77} ABQ\, (ABC)^{3\eta} C_K^{1+9\eta}.
\]
This bounds the triples of values uniformly in all three degrees.
In particular the spread constraint $s_V^2/b_V\le K^2$ in
Sikora's first question suffices.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:sik1}]
When $b_V\ge2$ apply~\eqref{eq:radprod} with $t=M^{1/d_V}$.
When $b_V=1$ all prime factors are at most $1+K$. In both cases
$R(V)\le C_K M^{2\theta_V}$. For $g=\gcd(AX,BY)$ we have
$g\mid AB\gcd(X,Y)$ by prime valuations, so
\[
   g\le6ABQ\min(R(X),R(Y))\le6ABQ C_K M^f
\]
because $2\min(\theta_X,\theta_Y)\le f$. In the sum divided by $g$
every prime at least five belongs to the support of $ABCXYZ$.
Its contribution to $F$ is at most its cube. Theorem~\ref{thm:quant}
therefore gives
\[
 M/g < 2^{77}\big(ABC\,R(X)R(Y)R(Z)\big)^{3\eta}
        \le 2^{77}(ABC\, C_K^3)^{3\eta} M^{6\eta f}.
\]
Multiplication by the bound for $g$ proves the result. Products
with extra factors equal to one may have many presentations. The
finiteness statement concerns the integers they represent.
\end{proof}

\subsection{Sparse factors and common prime support}
The estimate in~\cite[Lemma~13]{Sik} uses the whole interval of
factors and charges $2s_V^2/b_V$ in its exponential factor.
We may charge only distinct factors, and keep the repeated prime
support across the three products. For a presentation of $V$ let
$D_V$ be the set of distinct factors, and put
\[
 r_V=|D_V|,\qquad
 L(V)=\sum_{u\in D_V}\frac{u-b_V}{b_V},\qquad
 \rho=\sum_{V=X,Y,Z}\frac{r_V}{d_V},\qquad
 L=\sum_{V=X,Y,Z}L(V).
\]
All sums over $X,Y,Z$ count the three positions separately. Then
\begin{equation}\label{eq:sparse}
 \operatorname{rad}(V)\le\prod_{u\in D_V}u
 \le e^{L(V)} b_V^{r_V}\le e^{L(V)} V^{r_V/d_V},
 \qquad L(V)\le\frac{s_V(s_V+1)}{2b_V}.
\end{equation}
Indeed $\log(u/b_V)\le (u-b_V)/b_V$ and each difference from
zero through $s_V$ occurs at most once. The bound can be much
smaller than the span bound for sparse sets.

\begin{theorem}\label{thm:sparse}
Let $AX+BY=CZ=M$ as above and set $g_0=\gcd(X,Y)$.
Assume $L\le K+\lambda\log M$ and
$\rho+\lambda\le f$, with $K,\lambda\ge0$.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item Under Hypothesis~\ref{hyp:external}, put $b=3\eta$.
If $f<1/b$ and $g_0\le Q\operatorname{rad}(g_0)^{2b}$, then
\[
 M^{1-bf}<2^{77}ABQ\,(ABC)^b e^{bK}.
\]
\item Assuming only the rational $abc$ conjecture, take $f<1$ and
$g_0\le Q\operatorname{rad}(g_0)^2$. For any $b>1$ with $bf<1$,
the same conclusion holds with the $abc$ constant $C_{b-1}$
in place of $2^{77}$. This gives finiteness for fixed
$A,B,C,Q,K,f$ without an explicit numerical height bound.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:sparse}]
Let $g=\gcd(AX,BY)$, so $g_0\mid g$ and $g\mid ABg_0$.
Write $U=AX/g$, $V=BY/g$, $T=CZ/g$ and $R=\operatorname{rad}(UVT)$.
For every prime dividing $g$, all three original terms contain
the prime. Thus the three radicals pay for two copies of this prime
and a further copy if it survives normalization. For primes outside
$g$ at least one copy is available whenever needed. Consequently
\[
 \operatorname{rad}(g)^2 R
 \le\operatorname{rad}(AX)\operatorname{rad}(BY)\operatorname{rad}(CZ)
 \le ABC e^L M^\rho\le ABC e^K M^f ,
\]
where \eqref{eq:sparse} applies since $X,Y,Z\le M$.
In either case $g\le ABQ\operatorname{rad}(g)^{2b}$.
Theorem~\ref{thm:quant} gives $M/g<2^{77}R^{3\eta}$ because
$F(UVT)\le R^3$. In (ii) use $M/g<C_{b-1}R^b$ instead.
Multiplication and the preceding bound give both conclusions.
\end{proof}

For example $s_V^2/b_V\le H$ in all three positions gives $L\le3H$.
Part (i) then allows $\sum\theta_V<1/(3\eta)$ with a fixed margin,
for instance $\sum\theta_V\le1/16$. The previous estimate
in Corollary~\ref{cor:sik1} applies to a different class with no
restriction on $s_V$ when $b_V>1$. Its exponent $6\eta+1$ can
also be replaced by $6\eta$: use the same three-radical inequality
with $R(V)\le C_K M^{2\theta_V}$ and
$\operatorname{rad}(V)\le6R(V)$. This gives, under its hypotheses
except for $f<1/(6\eta)$ in place of the former restriction,
\[
 M^{1-6\eta f}<2^{77}ABQ\big(ABC(6C_K)^3\big)^{3\eta}.
\]
The conditional implication in~\cite[Theorem~12]{Sik} already treats
the full range $\sum\theta_V\le f<1$ for the original spread and
common-divisor assumptions. Part (ii) varies both assumptions, while
part (i) gives explicit constants for a smaller range under the
stated spectral input. Neither implication proves rational $abc$.

\subsection{Removing the restriction on the spread}
We give a complementary result in which the spread can be of
the same order as the degree, even for a fixed smallest factor.
We first discard all occurrences of one in each product. In this
subsection $b,s,d,\theta=(s+1)/d$ refer to the resulting
presentation, with $\theta=0$ for the empty product.
Thus the case where padding by ones made $\theta$ artificially
small is excluded. No bound on $s^2/b$ will be imposed.

\begin{lemma}\label{lem:spread}
For a product $V$ with $\theta\le1$, put
\[
 \psi(V)=
 \begin{cases}
   \theta/(\log2+\theta)& b=2,\\
   \theta &\text{otherwise}.
 \end{cases}
\]
Uniformly as $V\to\infty$ one has
$\log\operatorname{rad}(V)\le (\psi(V)+o(1))\log V$.
When $b=2$ and $v_2(V)$ stays bounded, one may replace
$\psi(V)$ by $\theta$. The first bound is sharp at every
limiting value $0<\theta\le1$ with $b=2$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:spread}]
We use the prime number theorem in the forms
$\vartheta(t)=\sum_{p\le t}\log p\sim t$ and $\pi(t)=o(t)$.
The radical is bounded by both $(b+s)^{s+1}$ and
$\exp(\vartheta(b+s))$. If $b\to\infty$ and $s\le b$, the
first bound divided logarithmically by $\log V\ge d\log b$
gives at most $\theta(1+\log2/\log b)$. If $s>b$ and
$b\to\infty$ the second gives $O(\theta/\log b)$. For bounded
$b$ and bounded $s$ the radical is bounded. For bounded $b$
with $s\to\infty$ we have $\log\operatorname{rad}(V)\le(1+o(1))s$,
which suffices when $b\ge3$ by $\log3>1$. It also suffices at
$b=2$ if all but a bounded number of factors are at least three.

At $b=2$ select one position for every distinct prime divisor
in which it occurs. The selected positions, counted once,
have product divisible by the radical and number at most
$\pi(s+2)$. Thus
\[
 \log V\ge\log\operatorname{rad}(V)+(d-\pi(s+2))\log2 .
\]
With $u=\log\operatorname{rad}(V)/d\le\theta+o(1)$ we obtain
$\log\operatorname{rad}(V)/\log V\le u/(u+\log2-o(1))$,
as required. The cases exhaust all subsequences upon passing
to further subsequences, which proves uniformity.
For sharpness fix $0<t\le1$, take primes $P\to\infty$,
include every prime up to $P$ once, and fill the remaining
positions with twos up to degree $\lceil(P-1)/t\rceil$.
Then $\theta\to t$ and $\log\operatorname{rad}(V)=\vartheta(P)$,
while $\log V=\vartheta(P)+(d-\pi(P))\log2$, giving the asserted limit.
\end{proof}

\begin{theorem}\label{thm:nospread}
Fix positive integer coefficients $A,B,C$ and $Q\ge1$.
Let $AX+BY=CZ=M$, $g_0=\gcd(X,Y)$, with $\theta_V\le1$
for each of the three products. Suppose
\[
 g_0\le Q\operatorname{rad}(g_0)^{2a},\qquad
                 \sum_{V=X,Y,Z}\psi(V)\le f<1/a .
\]
For fixed $f$ there are only finitely many triples of values
in each of the following settings:
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item $a=1$, assuming rational $abc$,
\item $a=3\eta$, assuming Hypothesis~\ref{hyp:external}.
\end{enumerate}
In particular if all nonempty products start at three or above,
(i) permits $\sum\theta_V\le f$ for every fixed $f<1$.
Even allowing twos, under Sikora's restriction
$g_0/\operatorname{rad}(g_0)\le Q$ it suffices in (i) that
\[
           \sum\theta_V\le F<1-(1-\sqrt{\log2})^2 .
\]
Thus $F=0.97$ is admissible with no restriction on the spreads
other than their contribution to this sum.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:nospread}]
Choose $a'>1$ with $a'f<1$ in (i), and take $a'=a$ in (ii).
With $g,R$ as in Theorem~\ref{thm:sparse} the argument there
yields
\[
 M\ll_{A,B,C,Q,a'}\left(\prod_{V=X,Y,Z}
                         \operatorname{rad}(V)\right)^{a'} .
\]
By Lemma~\ref{lem:spread} this is at most a constant times
$M^{a'f+o(1)}$ as $M\to\infty$. A bounded product in one
position contributes only $O(1)$ to the sum of logarithms.

For the last assertion, $g\mid ABg_0$ implies
$v_2(g)\le v_2(AB)+1+\log_2 Q$. The gcd of any two
of $AX,BY,CZ$ equals $g$. Hence at most one product can
have dyadic order above this fixed bound. On all other products
we may use $\theta_V$ in the radical estimate. The extra cost in
the remaining position is at most
\[
 \max_{t\ge0}\left(\frac{t}{\log2+t}-t\right)
       =(1-\sqrt{\log2})^2
\]
by differentiation. This leaves a fixed margin below one, as required.
\end{proof}

This applies to sequences outside the bounded-spread hypothesis
of~\cite[Conjecture~1 and Theorem~12]{Sik}. Sharpness in
Lemma~\ref{lem:spread} concerns a single product and does not
assert sharpness for triples satisfying the additive equation.
A further quantitative version uses the explicit rational
inequality of Alp\"oge, an anonymous collaborator and Claude
\cite{AACq}: in case (i) take $a'=1+1/(u+1)$ for an integer
$u$ with $a'f<1$. The same proof then gives the directly testable
bound
\[
 M\le ABQ\,2^{2^{2^{12u+90}}}
       \left(ABC\prod_{V=X,Y,Z}\operatorname{rad}(V)\right)^{a'} .
\]
This last step uses the indicated external constant, whereas
the finiteness argument requires only ordinary rational $abc$.

\subsection{A variable exceptional set}
For a finite set $S$ of primes put $P(S)=\prod_{p\in S,\ p\ge5}p$,
including the empty product.
\begin{corollary}\label{stmt:r6:1}
Under Hypothesis~\ref{hyp:external}, for any $k\ge4$ a primitive
progression of length $\ell\ge3$ which is $k$-full outside $S$ has
last term $w$ and common difference $d$ satisfying
\[
 1+(\ell-1)d\le w<2^{77.11}P(S)^{3\eta}.
\]
In particular $A_S^\infty(k)=2$ for each fixed finite $S$. If every
additional exceptional prime is at most $Y$, where $Y\ge5$, then
\[
 \#(S\setminus S_0)>
 \frac{\log(1+(\ell-1)d)-77.11\log 2}{3\eta\log Y}.
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{stmt:r6:1}]
The final triple is primitive since subtracting a multiple of $d$
does not change the gcd with $d$. For each prime $p\ge5$ outside $S$
that triple contributes no defect. For each prime in $S$ the exponent
in the defect is at most three, even when the order in the product
is arbitrarily large. Theorem~\ref{thm:quant} therefore bounds the
last term as claimed. The lower bound uses positivity of the initial
term. For fixed $S$ the bound on $w$ bounds both independent
positive integer parameters of the progression. Infinitely many pairs
exist by the construction in the proof of Theorem~\ref{thm:ap}.
Finally $P(S)\le Y^{\#(S\setminus S_0)}$ gives the last inequality.
\end{proof}

\section{Conclusions}
The dyadic estimate and the finite sum and difference tests give
an absolute upper bound of two for primitive fourth-full progressions
under Hypothesis~\ref{hyp:external}. Treating the order-one case at three additionally gives a classification with both small primes exempt. The four surviving sums account for the exceptional progressions and the corresponding Legendre parameters. The two finite verifications are logically separable. For orders at
least nineteen the surplus at a measured prime gives a separate
proof. For products the explicit bound uses the number of distinct
factors, their total displacement and the radical of the common
divisor. A proof using only the formalized statement of Beal's conjecture would still have to account for mixed prime multiplicities and the coefficients in these sums.

\section{Code and reproducibility}
The computational supplement~\cite{data} is identified by Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25250981}{10.5281/zenodo.25250981}.
Paths in this section are relative to \path{I/}. From the
archive root run \texttt{bash run.sh --check I} with Python
assertions enabled.

Proposition~\ref{prop:paper} and Theorems~\ref{thm:sparse} and~\ref{thm:nospread} do not use
the finite searches. Their estimates and comparisons are given in
the text. The default pass starts with \path{bounds.py}, which encloses
the logarithms and checks the height cutoffs. The exact odd-part
search in \path{dyadic.cpp} returns only $1+1=2$.
For the twenty remaining searches \path{counts.py} reconstructs
the candidate counts, and \path{audit.py} compares the two complete
records, all solutions and the four $j$-values. This pass checks
the recorded computations without repeating the full membership
loop.

Use \texttt{bash run.sh --full I} at the archive root to build
\path{frontier.cpp} and retest all $566\,004\,318\,658$ candidate
pairs. The bit filters serve only to reject misses. Positive tests
require exact integer comparisons. The alternative CUDA programs
\path{dy_gpu.py} and \path{frontier_gpu.py} have separate output
records. None of these programs establishes the spectral input.

\section*{Use of artificial intelligence}
ChatGPT and Codex were used to locate references, explore and review
arguments, check finite calculations and edit the exposition.

\end{document}